\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={An explicit counterexample to Skrzypek's maximal hyperplane conjecture in dimension fourteen}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\title{An explicit counterexample to Skrzypek's maximal hyperplane conjecture in dimension fourteen}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
In the real space $\ell_4^{14}$, that is, $\R^{14}$ with the norm $(\sum_i|x_i|^4)^{1/4}$, the hyperplane $x_1+\dots+x_{13}=0$ has a strictly larger relative projection constant than the hyperplane $x_1+\dots+x_{14}=0$. The relative projection constant of a hyperplane is the least operator norm of a linear projection onto it. This is an explicit counterexample to Skrzypek's conjecture that, for $1<p<\infty$, the hyperplane of vectors with coordinate sum zero has the largest relative projection constant among all hyperplanes of $\ell_p^n$, which Lewicki and Skrzypek proved for $n=3$. The inequality persists when the first normal $(1,\dots,1,0)$ is changed slightly enough, also to normals with no zero coordinate. Timofte's half-degree principle reduces the upper bound for the second hyperplane, a quartic inequality in fourteen variables, to vectors with at most two distinct coordinate values, and seven positive definite rational $3\times3$ matrices certify the resulting cases. For the two stated hyperplanes, and assuming the half-degree principle as a cited input, Lean checks the upper bound for one projection onto the second and the larger lower bound for every projection onto the first.

Earlier results already imply that the conjecture is false. For each $p\ne2$, a formula of Lewicki and Skrzypek for the norm of the centering projection in all sufficiently large dimensions, together with a direct-sum formula of Shekhtman and Skrzypek, implies that it fails in infinitely many dimensions, without naming one; we include a proof. Our contribution is the explicit counterexample in dimension fourteen and its certificate.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
All spaces are real. For a subspace $V$ of a finite-dimensional normed space $X$, the
relative projection constant is
\[
\lambda(V,X)=\inf\{\|P\| : P\colon X\to X \text{ linear},\ P(X)= V,\ P|_V=\mathrm{id}_V\}.
\]
By compactness this infimum is attained; see the introduction of \cite{LS16}.
Here $\ell_p^n$ is $\R^n$ with the norm $\|x\|_p=(\sum_i|x_i|^p)^{1/p}$. The hyperplanes of
$\ell_p^n$ are the subspaces $\ker f=\{x\in\R^n:\sum_i f_ix_i=0\}$ with $f\in\R^n$ nonzero.
Write $\one=(1,\dots,1)$, so that $\ker\one$ is the hyperplane of vectors with coordinate
sum zero. Call a hyperplane of $\ell_p^n$ \emph{maximal} if its relative projection constant
is the largest among all hyperplanes of $\ell_p^n$.

Skrzypek conjectured that $\ker\one$ is maximal \cite[Conjecture~1.1]{Sk09}: for $1<p<\infty$ and every nonzero $f\in\ell_q^n$, where $1/p+1/q=1$ (the normal $f$
represents a functional in the dual space $\ell_q^n$),
\[
\lambda(\ker f,\ell_p^n)\le\lambda(\ker\one,\ell_p^n).
\]
Cobzaş's review of \cite{LS16} describes $\ker\one$ as ``suspected to be the `worst'
(from this point of view) among the maximal subspaces of $\ell_p^n$'' \cite{Cob}. A formula
of Lewicki and Skrzypek \cite{LS16}, with one of Shekhtman and Skrzypek \cite{ShSk09},
already implies that the conjecture fails for every $p\ne2$ in infinitely many dimensions
(Proposition~\ref{known}), without naming a dimension. We show that in $\ell_4^{14}$ the
hyperplane $H$ below has a strictly larger constant than $K=\ker\one$, with a certificate
checked in exact arithmetic and in Lean (Theorem~\ref{main}).

\subsection{Main results}
Write $H=\ker(1,\dots,1,0)\subset\R^{14}$, with thirteen ones, and $K=\ker\one\subset\R^{14}$.

\begin{theorem}\label{main}
In real $\ell_4^{14}$,
\[
\lambda(H,\ell_4^{14})^4\ \ge\ \frac{111656559}{51820639}\ >\ \frac{1077}{500}\ \ge\ \lambda(K,\ell_4^{14})^4 .
\]
In particular $\lambda(H,\ell_4^{14})>\lambda(K,\ell_4^{14})$, and Skrzypek's conjecture fails for $p=4$, $n=14$.
\end{theorem}

The fractions are approximately $2.154674$ and exactly $2.154$. Since
$1.21156^4<\frac{111656559}{51820639}$ and $\frac{1077}{500}<1.21148^4$, we have
$\lambda(H,\ell_4^{14})\ge1.21156$ and $\lambda(K,\ell_4^{14})\le1.21148$.
The normal $(1,\dots,1,0)$ has a zero coordinate, which the conjecture allows. The
strict inequality persists under small changes of the normal.

\begin{corollary}\label{open}
There is $\varepsilon>0$ such that $\lambda(\ker f,\ell_4^{14})>\lambda(K,\ell_4^{14})$ for
every $f\in\R^{14}$ with $\max_i|f_i-f^0_i|<\varepsilon$, where $f^0=(1,\dots,1,0)$. In
particular $f=(1,\dots,1,\delta)$ is a counterexample for all sufficiently small $\delta>0$.
\end{corollary}

\subsection{Prior work}
For $n=2$ every hyperplane is a line and has constant $1$ by the Hahn--Banach theorem, and for $p=2$ and $n\ge2$ the orthogonal
projection onto any hyperplane has norm $1$ by Pythagoras's theorem; so the conjecture has content only for
$n\ge3$ and $p\ne2$.

In \cite{Sk09} Skrzypek computed $\lambda(\ker\one,\ell_p^n)$ for $n=3$ and $n=4$. For the
continuous space $L_p[0,1]$, Franchetti \cite{Fr90} proved that the norm of centering
$\xi\mapsto\xi-\int_0^1\xi$ is $\max_{0<\alpha<1}C_p(\alpha)$, for an explicit function $C_p$
\cite[(1.6), (1.7)]{SS}, which we recall in Section~\ref{sec:known}. Lewicki and Skrzypek
\cite{LS16} proved that, for each $p\ne2$ and all sufficiently large $n$,
$\lambda(\ker\one,\ell_p^n)$ is the larger of the values of $C_p$ at the two grid points $k/n$
next to its maximum point on $[0,1/2]$. They conjectured the same with the maximum over all
grid points $k/n$, $1\le k<n/2$, for $n\ge3$, and the two-point formula for $n\ge5$
\cite[Conjecture~2.29]{LS16}.
Their stated motivation was Skrzypek's conjecture that $\ker\one$ is ``the worst complemented
hyperplane''. Proposition~\ref{known} refutes Skrzypek's conjecture using only the proved
case of large $n$ and the direct-sum formula. The norm of centering a vector, that is, of
subtracting the mean of its $n$ coordinates, equals $\lambda(\ker\one,\ell_p^n)$ because centering is a
projection of least norm onto $\ker\one$. This is well known: \cite{LS16} refers to
\cite{BP88} for it, and \cite{Sk09} refers to \cite{LS07}. We include a short proof as
Lemma~\ref{centering}.

Warner's 2015 thesis, supervised by Skrzypek, gave numerical evidence that
$\ker(1,1,1)$ is maximal in $\ell_4^3$ \cite[Figure~5, p.~17, and Chapter~5, p.~34]{Wa15}. Lewicki and
Skrzypek \cite{LS24} then proved the conjecture for $n=3$; Skrzypek's 2025 abstract
describes this as ``confirming the $n=3$ case of the long standing conjecture''
\cite{Sk25}. Their method studies the largest norms, over $f$, of explicit families of projections
onto $\ker f$ \cite{Sk25}. The
conjecture concerns the least norm of a projection onto $\ker f$, not the norm of a
particular one.

Two recent results concern hyperplane projections in other finite-dimensional spaces.
Kobos proved that for some absolute constant $c>1$ and every $n\ge3$ there is an
$n$-dimensional real normed space in which every linear projection onto a hyperplane
has norm at least $c$ \cite[Theorem~1.1 with $k=1$]{Ko26}. Z.~He reported a bound, for $n\ge3$, on the
number of hyperplanes of an $n$-dimensional real normed space that attain Bohnenblust's
bound $2-2/n$ \cite{He26}.

\subsection{Our contribution and the proof}
A decrease of the centering norm from a dimension $n\ge2$ to a larger one gives a
counterexample. Centering is a projection of least norm onto $\ker\one$
(Lemma~\ref{centering}). For $2\le n<m$, leaving the last $m-n$ coordinates free preserves
the relative projection constant of the zero-sum hyperplane of $\R^n$ (Lemma~\ref{padding},
a case of Shekhtman and Skrzypek's direct-sum formula \cite[(8)]{ShSk09}). Thus if the
centering norm in $\ell_p^n$ exceeds that in $\ell_p^m$, the hyperplane $x_1+\dots+x_n=0$ of
$\ell_p^m$ has a larger constant than $\ker\one$ (Proposition~\ref{drop}). The grid formula of Lewicki and Skrzypek gives such
decreases for every $p\ne2$ in infinitely many dimensions, but names none
(Proposition~\ref{known}).

Our contribution is an explicit counterexample with a certificate: one decrease of the
centering norm, from $n=13$ to $m=14$ at $p=4$, proved exactly and checked in Lean. The
two bounds are proved directly in these dimensions and do not use the grid formula.
These two dimensions were chosen from a numerical estimate of the maximum point of $C_4$ on
$[0,1/2]$, which is not used in the proof.
Evaluating the centering projection on one vector gives the lower bound. The harder step
is the upper bound: it is a quartic inequality in fourteen real variables, which
Timofte's half-degree principle \cite{Ti,Ri} reduces to vectors with at most two distinct
coordinate values. Label the two values of such a nonconstant vector so that the first
occurs $j$ times, with $1\le j\le7$; each of these seven cases is settled by one positive
definite rational $3\times3$ Gram matrix. Section~\ref{checks} describes
the Lean formalization of Theorem~\ref{main} and the exact arithmetic checks.

\subsection*{Changes from version 1}
Version~1 of this paper (December 10, 2026), titled ``Skrzypek's maximal hyperplane conjecture is
false'', presented the counterexample as the disproof of the conjecture and treated Lewicki and
Skrzypek's formula \cite{LS16} only as motivation for it. In fact their formula, together with
Shekhtman and Skrzypek's direct-sum formula \cite{ShSk09}, already implies that the conjecture
fails (Proposition~\ref{known}). This version credits that consequence to those papers and
claims only the explicit counterexample in $\ell_4^{14}$ and its verification. It also corrects the credit for Lemma~\ref{centering}, which version~1 gave to
\cite{LS07} alone. Theorem~\ref{main}, its proof and its Lean formalization are unchanged.

\section{Projections onto zero-sum hyperplanes}
Let $1<p<\infty$. For $n\ge2$ let $P_n\colon\R^n\to\R^n$ be centering,
$P_nx=x-\bar x\,\one$, where $\bar x=\frac1n\sum_i x_i$, and let $\|P_n\|_p$ be its
norm on $\ell_p^n$. Each $P_n$ is a projection onto $\ker\one$, and $\|P_n\|_p\ge1$.

\begin{lemma}\label{form}
Let $f\in\R^n$ be nonzero. A linear map $P$ is a projection onto $\ker f$ if and only if
$Px=x-f(x)z$ for some $z$ with $f(z)=1$, where $f(x)=\sum_if_ix_i$.
\end{lemma}

\begin{proof}
Such a map fixes $\ker f$ and has image in $\ker f$, since $f(x-f(x)z)=0$. Conversely
let $P$ be a projection onto $\ker f$ and pick $x_0$ with $f(x_0)=1$. For every $x$
the vector $x-f(x)x_0$ lies in $\ker f$, so $P(x-f(x)x_0)=x-f(x)x_0$, that is,
$Px=x-f(x)z$ with $z=x_0-Px_0$ and $f(z)=f(x_0)=1$.
\end{proof}

The next lemma is well known; see the proof of \cite[Lemma~2.1]{LS16}. We include a short
proof.

\begin{lemma}\label{centering}
$\lambda(\ker\one,\ell_p^n)=\|P_n\|_p$.
\end{lemma}

\begin{proof}
Let $P$ be a projection onto $\ker\one$. Each coordinate permutation $\sigma$ is an
isometry of $\ell_p^n$ preserving $\ker\one$, so $\sigma^{-1}P\sigma$ is a projection
onto $\ker\one$ of norm $\|P\|$. Their average $\bar P$ over all $\sigma$ (the
finite-group case of Rudin's averaging argument \cite{Ru62}) is a
projection onto $\ker\one$ with $\|\bar P\|\le\|P\|$ that commutes with every
permutation. By Lemma~\ref{form}, $\bar Px=x-(\sum_ix_i)z$ with $\sum_iz_i=1$.
Since $\sigma\bar P\sigma^{-1}x=x-(\sum_ix_i)\,\sigma z$, commuting with every
$\sigma$ gives $\sigma z=z$ for all $\sigma$, so $z=\one/n$ and
$\bar P=P_n$. Hence $\|P\|\ge\|P_n\|_p$.
\end{proof}

For $2\le n<m$ let $H_n^{(m)}=\{x\in\R^m:x_1+\dots+x_n=0\}=\ker(1,\dots,1,0,\dots,0)$,
with $n$ ones. The next lemma is the case of Shekhtman and Skrzypek's formula for the
relative projection constant of an $\ell_p$-direct sum of subspaces
\cite[(8)]{ShSk09} in which the second summand is all of $\ell_p^{m-n}$, whose
constant is $1$. We include a short proof for completeness.

\begin{lemma}\label{padding}
$\lambda(H_n^{(m)},\ell_p^m)=\|P_n\|_p$.
\end{lemma}

\begin{proof}
Write $x=(u,v)$ with $u\in\R^n$, $v\in\R^{m-n}$, so that $H_n^{(m)}=\ker\one_n\times\R^{m-n}$.
Let $Q$ be a projection of $\ell_p^m$ onto $H_n^{(m)}$, and let $Q'u$ be the first $n$
coordinates of $Q(u,0)$. Then $Q'$ maps $\R^n$ into $\ker\one_n$, it fixes $\ker\one_n$
because $Q$ fixes $(u,0)$ for $u\in\ker\one_n$, and
$\|Q'u\|_p\le\|Q(u,0)\|_p\le\|Q\|\,\|u\|_p$. By Lemma~\ref{centering}, $\|Q\|\ge\|P_n\|_p$.
Conversely $P_n\oplus\mathrm{id}$ is a projection onto $H_n^{(m)}$, and
$\|(P_nu,v)\|_p^p=\|P_nu\|_p^p+\|v\|_p^p\le\|P_n\|_p^p(\|u\|_p^p+\|v\|_p^p)$ because
$\|P_n\|_p\ge1$.
\end{proof}

\begin{proposition}\label{drop}
If $2\le n<m$ and $\|P_n\|_p>\|P_m\|_p$, then
$\lambda(H_n^{(m)},\ell_p^m)>\lambda(\ker\one,\ell_p^m)$, so the conjecture fails in $\ell_p^m$.
\end{proposition}

\begin{proof}
Combine Lemmas~\ref{padding} and \ref{centering}.
\end{proof}

\section{What the earlier results imply}\label{sec:known}
For $1<p<\infty$ and $0\le\alpha\le1$ let
\[
C_p(\alpha)=\bigl(\alpha^{p-1}+(1-\alpha)^{p-1}\bigr)^{1/p}
\bigl(\alpha^{1/(p-1)}+(1-\alpha)^{1/(p-1)}\bigr)^{1-1/p},
\]
as in \cite[(1.7)]{SS}; Franchetti's constant for $L_p[0,1]$ is $\max_{0<\alpha<1}C_p(\alpha)$
\cite{Fr90}, \cite[(1.6)]{SS}. The function $C_p$ is continuous on $[0,1]$, with
$C_p(0)=C_p(1/2)=1$, and real analytic on $(0,1)$, being built from $t^{p-1}$,
$t^{1/(p-1)}$, $(1-t)^{p-1}$ and $(1-t)^{1/(p-1)}$. For $p\ne2$, $C_p$ attains its maximum
on $[0,1/2]$ at a unique point $\alpha_p$. Pinelis proved this uniqueness for $C_p^p$
\cite[Proposition~2.2]{Pi13}, and Lewicki and Skrzypek also proved $\alpha_p\in(0,1/6)$
\cite[Theorem~2.21]{LS16}. The norm on
the uniform $n$-point probability space is $n^{-1/p}\|\cdot\|_p$, so the centering constant
of that space in \cite[(1.11)]{SS} is $\|P_n\|_p$. We use the formula of Lewicki and
Skrzypek \cite[Theorem~2.28]{LS16}, which they write for $\|P_n\|_p^{-p}$ in the variable
$k/(n-k)$, in the equivalent form given by Shargorodsky and Sharia \cite[(1.11)]{SS}: for each fixed $p\ne2$ there is $N$ such that for all $n\ge N$,
\[
\|P_n\|_p=\max\bigl\{C_p\bigl(k_1(n)/n\bigr),\,C_p\bigl(k_2(n)/n\bigr)\bigr\},\qquad
k_1(n)=\lfloor n\alpha_p\rfloor,\quad k_2(n)=\lceil n\alpha_p\rceil.
\]
(In \cite{SS}, $k_1$ is the largest integer $k$ with $k/n\le\alpha_p$ and $k_2$ the least
with $\alpha_p\le k/n<1/2$; these are $\lfloor n\alpha_p\rfloor$ and $\lceil n\alpha_p\rceil$
once $n(1/2-\alpha_p)>1$, which we may assume by enlarging $N$.)

\begin{proposition}\label{known}
For each $p\in(1,\infty)$ with $p\ne2$, there are infinitely many $n$ with
$\|P_n\|_p>\|P_{n+1}\|_p$, and for each of them
$\lambda(H_n^{(n+1)},\ell_p^{n+1})>\lambda(\ker\one,\ell_p^{n+1})$.
\end{proposition}

\begin{proof}
The idea is that infinitely often the grid of step $1/n$ comes very close to $\alpha_p$,
while both points of the grid of step $1/(n+1)$ next to $\alpha_p$ stay at distance of
order $1/n$ from it. Write $C=C_p$, $\alpha=\alpha_p$ and $\ell(t)=C(\alpha)-C(t)$, so
$\ell\ge0$ on $[0,1/2]$, and let $\|y\|$ denote the distance from $y\in\R$ to the nearest
integer. If $\ell$ vanished on a neighborhood of $\alpha$ it would vanish on $(0,1)$ by
analyticity, against uniqueness of $\alpha$. So the Taylor expansion of $\ell$ at the
interior minimum point $\alpha$ starts with $ah^{2s}$ for some $a>0$ and $s\ge1$, and there
is $\delta\in(0,\alpha)$ with $\tfrac a2h^{2s}\le\ell(\alpha+h)\le2ah^{2s}$ for $|h|\le\delta$.

Fix $\varepsilon\in(0,\alpha/2)$ with $4\varepsilon^{2s}<(\alpha/4)^{2s}$. There are
infinitely many $n$ with $\|n\alpha\|\le\varepsilon$: the multiples of the denominator if
$\alpha$ is rational, and by Dirichlet's approximation theorem otherwise. Take such an
$n\ge N$ with $1/n<\delta$. The points $k_i(n)/n$ and $k_i(n+1)/(n+1)$, $i=1,2$, all lie
within $1/n<\delta$ of $\alpha$. One of $k_1(n),k_2(n)$ is the integer nearest to $n\alpha$,
so $\|P_n\|_p\ge C(\alpha)-2a(\|n\alpha\|/n)^{2s}\ge C(\alpha)-2a\varepsilon^{2s}n^{-2s}$.
Since $\|(n+1)\alpha\|\ge\alpha-\|n\alpha\|\ge\alpha-\varepsilon\ge\alpha/2$, each
$t=k_i(n+1)/(n+1)$ satisfies $|t-\alpha|\ge\|(n+1)\alpha\|/(n+1)\ge\alpha/(4n)$, so
\[
\|P_{n+1}\|_p\le C(\alpha)-\tfrac a2(\alpha/4)^{2s}n^{-2s}
<C(\alpha)-2a\varepsilon^{2s}n^{-2s}\le\|P_n\|_p .
\]
The last assertion is Proposition~\ref{drop} with $m=n+1$.
\end{proof}

The cited formula holds for all sufficiently large $n$ and gives no explicit $N$, so this
argument names no dimension in which the conjecture fails. At $p=4$, comparing the
centering norms in dimensions $13$ and $14$ gives an explicit counterexample in
dimension $14$.

\section{Proof of Theorem~\ref{main}}
Let $p=4$ and write $T=1077/500$ and $L=111656559/51820639$. For $y\in\R^n$,
$\|y\|_4^4=\sum_iy_i^4$.

\paragraph{The lower bound.}
By Lemma~\ref{padding}, $\lambda(H,\ell_4^{14})=\|P_{13}\|_4$. Take
$x=(16,-7,\dots,-7)\in\R^{13}$. Then $\sum_ix_i=-68$, $\bar x=-68/13$,
$\sum_ix_i^4=16^4+12\cdot7^4=94348$ and $P_{13}x=\frac1{13}(276,-23,\dots,-23)$, so
\[
\frac{\|P_{13}x\|_4^4}{\|x\|_4^4}=\frac{276^4+12\cdot23^4}{13^4\cdot94348}=L,
\qquad L-T=\frac{17451297}{25910319500}>0 .
\]
Hence $\lambda(H,\ell_4^{14})^4\ge L>T$.

\paragraph{The upper bound.}
Since $P_{14}$ is a projection onto $K$, it suffices to show $\|P_{14}x\|_4^4\le T\|x\|_4^4$
for all $x\in\R^{14}$, that is, that the polynomial
\[
F(x)=T\sum_{i=1}^{14}x_i^4-\sum_{i=1}^{14}(x_i-\bar x)^4
\]
is nonnegative on $\R^{14}$. The polynomial $F$ is symmetric under coordinate
permutations and has degree $4$ (indeed $F(\one)=14T\ne0$ and $F$ is homogeneous of
degree $4$). We use the following theorem as a cited input.

\begin{theorem}[Timofte's half-degree principle {\cite{Ti}; \cite[Theorem~1.3]{Ri}}]\label{half}
Let $F\in\R[x_1,\dots,x_n]$ be symmetric of degree $d$ and $k=\max\{2,\lfloor d/2\rfloor\}$.
Then $F\ge0$ on $\R^n$ if and only if $F(x)\ge0$ for every $x\in\R^n$ with at most $k$
distinct coordinates.
\end{theorem}

For $d=4$ we have $k=2$. If $x=b\one$ has one distinct coordinate, then
$F(x)=14Tb^4\ge0$. Otherwise $x$ takes a value $b+g$ in $j$ coordinates and a value
$b$ in the other $k'=14-j$ coordinates, where $g\ne0$, and by exchanging the two values
we may take $1\le j\le7$. Then $\bar x=b+jg/14$, the centered values are $k'g/14$ and
$-jg/14$, and
\[
\frac{F(x)}{T}=j(b+g)^4+k'b^4-K_jg^4,\qquad K_j=\frac{jk'^4+k'j^4}{T\cdot14^4}.
\]
For every real $t$ this equals $v^{\mathsf T}M_jv$ with $v=(b^2,bg,g^2)$ and
\[
M_j=\begin{pmatrix}14&2j&t\\2j&6j-2t&2j\\t&2j&j-K_j\end{pmatrix},
\]
as the expansion $j(b+g)^4+k'b^4=14b^4+4jb^3g+6jb^2g^2+4jbg^3+jg^4$ shows. With the
values of $t$ in Table~\ref{gram}, all three leading principal minors of $M_j$ are
positive, so $M_j$ is positive definite by Sylvester's criterion and $F(x)\ge0$.
Theorem~\ref{half} now gives $F\ge0$ on $\R^{14}$, hence
$\lambda(K,\ell_4^{14})^4\le\|P_{14}\|_4^4\le T$. This proves Theorem~\ref{main}.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
$j$ & $t$ & $K_j$ & second minor & determinant\\\hline
1 & $-2/3$ & $255125/738822$ & $296/3$ & $10540/3324699$\\
2 & $0$ & $62000/123137$ & $152$ & $426960/123137$\\
3 & $-1$ & $133375/246274$ & $244$ & $474882/123137$\\
4 & $0$ & $190000/369411$ & $272$ & $19246912/369411$\\
5 & $0$ & $114375/246274$ & $320$ & $6327400/123137$\\
6 & $1$ & $52000/123137$ & $332$ & $11057510/123137$\\
7 & $1$ & $875/2154$ & $364$ & $8762/1077$
\end{tabular}
\caption{Gram parameters for the two-valued vectors. The first leading minor is $14$
in every row.}\label{gram}
\end{table}

\begin{remark}
The rational bounds $L$ and $T$ differ by about $6.7\cdot10^{-4}$. The comparison concerns
the two dimensions $13$ and $14$ only, and the computation and the Lean check are at
$p=4$. The same hyperplanes also give a counterexample in $\ell_{4/3}^{14}$. The matrix of
$P_n$ is symmetric, so $P_n$ is its own adjoint under the pairing $\sum_ix_iy_i$, and
hence $\|P_n\|_{4/3}=\|P_n\|_4$; Lemmas~\ref{centering} and \ref{padding} hold for every
$1<p<\infty$. We have not determined the least dimension in which the conjecture fails
for $p=4$, nor certified a counterexample for exponents other than $4$ and $4/3$; by
Proposition~\ref{drop} any certified decrease of $n\mapsto\|P_n\|_p$ gives one, and
Proposition~\ref{known} shows that such decreases exist for every $p\ne2$.
\end{remark}

\section{Proof of Corollary~\ref{open}}
Let $e_1$ be the first standard basis vector, so $f^0(e_1)=1$. For $f$ near $f^0$ we
have $f(e_1)=f_1\ne0$, and replacing $f$ by $f/f_1$ changes neither $\ker f$ nor the
conclusion, so we may assume $f(e_1)=1$; then $f\to f^0$ still holds. Put
$S=I+e_1\,(f^0-f)^{\mathsf T}$, that is, $Sx=x+(f^0(x)-f(x))e_1$. Then
$f(Sx)=f(x)+f^0(x)-f(x)=f^0(x)$, so $S$ maps $\ker f^0$ into $\ker f$, and $S\to I$
as $f\to f^0$. When $\|S-I\|<1$, $S$ is invertible, $S(\ker f^0)=\ker f$, and
$\|S^{-1}\|\to1$. If $P$ is a projection onto $\ker f^0$ then $SPS^{-1}$ is a
projection onto $\ker f$, and conversely. Hence
\[
\frac{\lambda(\ker f^0,\ell_4^{14})}{\|S\|\,\|S^{-1}\|}\le\lambda(\ker f,\ell_4^{14})\le\|S\|\,\|S^{-1}\|\,\lambda(\ker f^0,\ell_4^{14}),
\]
so $\lambda(\ker f,\ell_4^{14})\to\lambda(H,\ell_4^{14})$ as $f\to f^0$. Since
$\lambda(H,\ell_4^{14})>\lambda(K,\ell_4^{14})$ by Theorem~\ref{main}, the strict
inequality holds for all $f$ close enough to $f^0$.

\section{Verification and reproducibility}\label{checks}
\paragraph{Formal verification.}
Theorem~\ref{main} is formalized in Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}. Its formal
statement is the theorem \texttt{skrzypek\_counterexample\_l4\_14} in the file
\texttt{Challenge.lean}. With coordinates $x=(x_0,\dots,x_{13})$ and real linear maps
$P,Q\colon\R^{14}\to\R^{14}$, it reads as follows.
\begin{align*}
&\bigl(\exists P,\ (\forall x,\ \textstyle\sum_{i<14}(Px)_i=0)\ \wedge\
(\forall x,\ \textstyle\sum_{i<14}x_i=0\Rightarrow Px=x)\\
&\qquad\wedge\ (\forall x,\ \textstyle\sum_{i<14}(Px)_i^4\le T\sum_{i<14}x_i^4)\bigr)\\
\wedge\ &\bigl(\forall Q,\ (\forall x,\ \textstyle\sum_{i<13}(Qx)_i=0)\Rightarrow
(\forall x,\ \textstyle\sum_{i<13}x_i=0\Rightarrow Qx=x)\\
&\qquad\Rightarrow\exists x,\ 0<\textstyle\sum_{i<14}x_i^4\ \wedge\
L\sum_{i<14}x_i^4\le\sum_{i<14}(Qx)_i^4\bigr)\\
\wedge\ &T<L,
\end{align*}
with $T$ and $L$ written as rational literals. Since $\sum_ix_i^4=\|x\|_4^4$, and a linear
map with image in a hyperplane that fixes it is a projection onto it
(Lemma~\ref{form}), the three conjuncts say that one projection onto $K$ has
$\|P\|^4\le T$, that every projection onto $H$ has $\|Q\|^4\ge L$, and that $T<L$: the
inequality of Theorem~\ref{main}.

The lower bound is proved over all projections $Q$ directly: it averages a tangent-line
inequality for $s\mapsto s^4$ over the thirteen placements of the coordinate $16$ in the
test vector, which replaces Lemmas~\ref{centering} and \ref{padding} in the formal
proof, and it uses only Lean's standard axioms. The upper bound builds the quartic $F$
as a multivariate polynomial, proves its symmetry and degree bound, and checks the seven
Gram identities, that each second leading minor is positive and that each determinant is
nonnegative, which suffices for $F\ge0$. Theorem~\ref{half} enters as one axiom, stated for every $n$
and every real polynomial invariant under coordinate permutations, with $d$ its total
degree. Corollary~\ref{open} and the counterexample at $p=4/3$ are not
formalized. The two modules that contain the proof of Theorem~\ref{main},
\texttt{CenteringQuartic} and \texttt{ProjectionComparison}, were also checked by
Lean4Lean \cite{L4L}, an independent implementation of Lean's kernel. The short module
\texttt{Challenge}, which restates the comparison proved in \texttt{ProjectionComparison}
as the display above, was checked by Lean's own kernel only.

The first assertion of Proposition~\ref{known} is also formalized and checked by Lean's own
kernel. This is the theorem \texttt{centering\_norm\_decreases} in the file
\texttt{CenteringDecrease.lean}. For every real $p$, every $\alpha\in(0,1/6)$ and every real sequence $(N_n)$,
it assumes that $C_p(x)<C_p(\alpha)$ for all $x\ne\alpha$ in $[0,1/2]$ and that, for all
sufficiently large $n$, $N_n$ is the larger of the values of $C_p$ at $\lfloor n\alpha\rfloor/n$
and $\lceil n\alpha\rceil/n$, and it concludes that $N_{n+1}<N_n$ for infinitely many $n$. By the
results of Lewicki and Skrzypek quoted in Section~\ref{sec:known}, $N_n=\|P_n\|_p$ satisfies
these hypotheses when $p\ne2$. Lean does not check those results or
Proposition~\ref{drop}, which turns the decrease into a comparison of hyperplanes.

\paragraph{Exact arithmetic.}
Two short programs using exact rational arithmetic recheck the Gram identities and the
positive definiteness of the matrices $M_j$ of Table~\ref{gram}, and check that the test vector's ratio equals $L$
exactly and exceeds $T$. The second program also verifies the upper bound by a different
route. Let $x\in\R^{14}$ have $j$ entries equal to $a$ and $k'=14-j$ entries equal to
$b$, with $1\le j\le13$. For $x\ne0$ we bound the ratio $\|P_{14}x\|_4^4/\|x\|_4^4$. By
Hölder's inequality, $|a-b|^4\le(j^{-1/3}+k'^{-1/3})^3(ja^4+k'b^4)$, so the ratio is at
most $(j^3+k'^3)(j^{1/3}+k'^{1/3})^3/14^4$. This value is $C_4(j/14)^4$, with $C_p$ the
function of \cite[(1.7)]{SS}; it is the sharp two-point value computed by Móri
\cite[Theorem~2.1 and its proof]{Mo09}, see also \cite[(1.7)--(1.9)]{SS}. Rational upper
bounds for the cube roots show that each of these thirteen values is below $T$.

\paragraph{Reproducing the checks.}
The arithmetic checks need only the Python standard library, and the Lean project builds
with Lake against the pinned Mathlib. The commands and timings are in the accompanying
README.

\end{document}